\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{assumption}{Hypothesis}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\divi}{\operatorname{div}}
\title{Squarefree Values of Multivariable Polynomials\\in Rectangular Boxes}
\author{Ma Yicen}
\date{16 December 2026\\[3pt]\small Conditional research manuscript}
\begin{document}
\maketitle
\begin{abstract}
Assuming the rational-point form of the truncated Vojta inequality, we
obtain a power-saving asymptotic for squarefree values of a fixed
squarefree polynomial on rectangular integer boxes, without restrictions
on the side-length ratios. To treat large prime-square divisors, we group
nearby points into configurations and use a log-canonical height
comparison to force configurations of bad points into a proper closed
set. A separate one-coordinate lifting estimate handles intermediate
primes in boxes with unequal sides.
\end{abstract}

\section{Statement}
Let $F\in\Z[x_1,\ldots,x_m]$ be nonconstant and squarefree over $\Q$.
For positive integers $X_i$ write
\[
 \mathcal B=\prod_i[1,X_i]_{\Z},\qquad V=\prod_iX_i,\qquad
 B=\min_i X_i,\quad X=\max_iX_i.
\]
Let $\rho_F(q)$ be the number of zeros of $F$ in $(\Z/q\Z)^m$.
Squarefree values may have either sign, but exclude zero.

\begin{assumption}[Truncated Vojta inequality for rational points]\label{hyp}
For a smooth projective geometrically integral variety $Z/\Q$, a
reduced simple normal-crossings boundary $D$, a big line bundle $M$,
and fixed $\epsilon>0$ and finite $S$ containing the infinite place,
there is a proper closed set $W\subset Z$ such that on
$(Z\setminus(D\cup W))(\Q)$,
\[
 h_{K_Z+D}\le N^{(1)}_S(D,\cdot)+\epsilon h_M+O(1).
\]
Heights are logarithmic; at good primes outside $S$ the truncated
count contributes $\log p$ when a rational point specializes into $D$,
independently of intersection multiplicity.
\end{assumption}

\begin{theorem}\label{main}
Assume Hypothesis~\ref{hyp}. There is $c_F>0$ such that, uniformly in
the side lengths,
\[
 \#\{x\in\mathcal B:F(x)\text{ is squarefree}\}
 = V\prod_p\left(1-\frac{\rho_F(p^2)}{p^{2m}}\right)+O_F(VB^{-c_F}).
\]
For any fixed $\eta>0$, the number of $x\in\mathcal B$ with $F(x)\ne0$
and $p^2\mid F(x)$ for some prime $p>X^\eta$ is
$O_{F,\eta}(VB^{-c_{F,\eta}})$ for some $c_{F,\eta}>0$.
\end{theorem}

Poonen~\cite{poonen}, Theorem 3.2 and Corollary 3.3, finds the local
product under $abc$ for a weak rectangular density. Section 2 and the
remark after Lemma 6.2 there distinguish that limit from the simultaneous
rectangular limit. Theorem~\ref{main} gives a quantitative simultaneous
limit under a stronger hypothesis. The cube case of its large-prime
bound addresses Bernert's question~\cite{bernert} in the squarefree
polynomial setting; signed cubes follow by coordinate reflections and
discarding coordinate hyperplanes. The input is stated explicitly;
see \cite{vojta} for a recent preprint on the underlying inequality.
We do not verify that preprint here.

\section{Grid estimates}
Probabilities and expectations below are for independent uniform
coordinates in the indicated box. The zero proportion of a nonzero
polynomial of degree at most $d$ on any product grid of shortest side
$B$ is at most $d/B$. Indeed, for a polynomial of last-variable degree
$r$, its leading coefficient has base degree at most $d-r$; outside
the exceptional base fibers there are at most $r$ roots.

Writing $F=\sum_\alpha c_\alpha x^\alpha$, put
$L=\log\max_{c_\alpha\ne0}\prod_i X_i^{\alpha_i}$ and $d=\deg F$.
For each fixed $\delta>0$,
\begin{equation}\label{small}
 \Pr(|F(x)|<e^L B^{-\delta})
 \ll_{F,\delta} B^{-\delta/(md)}+B^{-1}.
\end{equation}
To see this, scale the grid to $[0,1]^m$ and the values by $e^{-L}$.
The resulting polynomial has some coefficient of modulus at least
one. If a fraction $\theta$ of points is bad, at least a fraction
$\theta/2$ of base fibers have bad fraction at least $\theta/2$.
If $\theta>C_{m,d}/B$, each such fiber has $d+1$ bad nodes separated
by $\gg_d\theta$, by the grid mesh bound. Interpolation bounds all
last-variable coefficients by $O_d(\theta^{-d}B^{-\delta})$ on that
base set. Iterating for the remaining variables bounds every
coefficient by $O_{m,d}(\theta^{-md}B^{-\delta})$. The finite losses of
factors two in the selected fractions are absorbed by $C_{m,d}$.
This proves \eqref{small}.

\begin{lemma}\label{common}
For fixed coprime integral polynomials $F,G$ and $2\le M_0\le B$,
\[
 \Pr(\exists p>M_0:\ p\mid F(x),\ p\mid G(x))
 \ll_{F,G} M_0^{-1}+B^{-1}.
\]
\end{lemma}
\begin{proof}
For any fixed nonzero integral polynomial $R$,
\[
 \mathbb E\left[\mathbf 1_{R(x)\ne0}
                 \sum_{\substack{p>M_0\\p\mid R(x)}}p^{-1}\right]
 \ll_R M_0^{-1}.
\]
Induct on dimension, taking a longest coordinate of length $T$.
For $p>T$ each nonzero value has $O_R(1)$ such divisors because
$|R(x)|\ll_R T^{\deg R}$ (constants are treated directly).
For $p\le T$ a nonzero reduction in that coordinate has conditional
root fraction $O_R(1/p)$. If the reduction is identically zero but
the value is nonzero, some evaluated coefficient is nonzero and a
multiple of $p$. Sum the weighted bounds for these coefficient
polynomials by induction.

For the lemma, eliminate a longest coordinate of length $T$ by a
B\'ezout identity over the fraction field in the other variables.
Clearing denominators gives a nonzero base polynomial $R$ in $(F,G)$
over the integers. Fibers with $R=0$ cost $O(B^{-1})$. For the other
fibers any common prime divides $R$. If at least one reduction in
the last coordinate is nonzero, its root fraction is
$O(1/p+1/T)$; the weighted estimate handles $p\le T$, while the
$O(1)$ possibilities above $T$ cost $O(T^{-1})$. If both reductions
are identically zero, all evaluated coefficients vanish modulo $p$.
The coefficient polynomials have no common nonconstant factor, so
two fixed integral linear combinations of them can be chosen
coprime: having fixed one nonzero combination, avoid the proper
subspaces corresponding to its irreducible factors. Apply induction
to the pair on the base. The dimension-zero case is immediate.
\end{proof}

\begin{lemma}\label{gcd}
For fixed coprime nonzero integral polynomials $F,G$ and fixed
$0<\delta<1/2$, the fraction with both values nonzero and
$\gcd(F(x),G(x))>B^\delta$ is $O_{F,G,\delta}(B^{-c})$ for some $c>0$.
\end{lemma}
\begin{proof}
The constant case is immediate. Otherwise let $d$ bound their
degrees and let $r(e)$ denote the fraction of common zeros modulo
$e$. For prime powers,
\[
 r(p^k)\ll_{F,G}\min(p^{-2},p^{-k/d}).
\]
Use a fixed unimodular change of coordinates whose last column is a
primitive vector on which the top form of $F$ is nonzero. Then $F$
has a constant nonzero leading coefficient $a$ in the last
variable. Outside finitely many primes elimination restricts the
base modulo $p$ to $O(p^{m-2})$ values, and each fiber has at most
$d$ roots. In dimension one sufficiently large primes have no common
roots. This gives the first bound. For the second, factor in the
last variable over an algebraic closure of $\Q_p$ for each fixed base.
A solution modulo $p^k$ is within valuation at least
$(k-v_p(a))/\deg F$ of some root. Integral points in each such ball
lie in a single congruence class at the ceiling precision (or have
no restriction at nonpositive precision). The finitely many
exceptional primes only change constants in these two bounds.

The Chinese remainder theorem now gives
$\sum_{e\ge1} e^{1/(4d)}r(e)<\infty$: the weighted terms for $k\le2d$
are $O(p^{-3/2})$ and the rest are $O(p^{-3k/(4d)})$.
Use Lemma~\ref{common} with $M_0=B^{\delta/2}$. If the gcd exceeds
$M_0^2$ and has no prime factor above $M_0$, multiplying its prime
factors one at a time produces a divisor $M_0<e\le M_0^2$.
Here $e\le B$, so the simultaneous zero probability is at most
$2^m r(e)$. The weighted series supplies the saving.
\end{proof}

\section{The configuration compactification}
To prove the large-prime part of Theorem~\ref{main}, omit any unused
variables: the shortest relevant side can only increase and the
longest can only decrease. Choose an integral directional derivative
$G$ coprime to $F$. For each irreducible factor of $F$ in characteristic
zero the directions annihilating its derivative form a proper subspace;
avoid these finitely many subspaces and use squarefreeness.

Fix an integer $t\ge2$ with $t\eta>m+2$. For $t$ points $y_j$ use the
independent affine coordinates $u=(x,a_2,\ldots,a_t)$ with $x=y_1$,
$a_j=y_j-y_1$ and $a_1=0$. Set $A_j=F(x+a_j)$,
$G_j=G(x+a_j)$, and $U=\A^{mt}\setminus\{\prod_j A_j=0\}$.
Form the monomial map to projective space using $1$, all coordinates,
all monomials of the $A_j$, and all their monomial divisors.
Take the closure of its graph together with the coordinate maps to
$(\PP^1)^{mt}$. The first projective coordinate is nonzero precisely
on the affine graph: in that chart the monomial and coordinate
relations are closed and recover the affine coordinates. Resolve
the complement of $U$, preserving $U$, to obtain a smooth projective
$Z$ with reduced simple normal-crossings boundary $D=Z\setminus U$.
The pullback $M$ of the projective hyperplane bundle is big, since the
monomial map is birational onto its image.

Let $s_0,s_j,r_j$ be the sections corresponding to $1,A_j,G_j$;
the derivative monomials are present among the monomial divisors.
Denote by $E_j$ the coefficientwise minimum of the zero divisors
of $s_j,s_0$, and by $J_j$ the corresponding minimum for $s_j,r_j$.
Write $P_i$ for the polar divisor of the $i$th coordinate. With
$K_Z=\divi(\bigwedge_i du_i)$, for a fixed $C>0$ we have
\begin{equation}\label{div}
 K_Z+D\ \ge\ \sum_j\divi(s_j)-\sum_iP_i-C\sum_j(E_j+J_j).
\end{equation}
Indeed, above infinity $s_0$ vanishes. Writing the volume form as
$(\prod_i u_i)\bigwedge_i d\log u_i$ shows
$K_Z+D\ge-\sum_iP_i$ there: a wedge of logarithmic differentials
has at most a simple pole at any prime divisor because a uniformizer
can occur at most once in the wedge. Additional positive orders of
$s_j$ above infinity are supported on $E_j$. Over the affine chart,
where each vanishing $A_j$ has $G_j\ne0$, these vanishing functions
are local parameters in distinct $y_j$-blocks. The pullback of
$(\bigwedge_i du_i)/\prod_j A_j$ has at most a simple pole along
each divisor there, by the same logarithmic differential argument.
All remaining failures of the inequality without the correction
are supported on the $J_j$. Finitely many divisor coefficients
therefore determine a suitable $C$. The effective difference in
\eqref{div} is supported in $D$.

At $u\in U(\Q)$ and with $H=h_M(u)$, we also have
\begin{equation}\label{pair}
 h_{E_j}(u)\le H-h([A_j:1])+O(1),\qquad
 h_{J_j}(u)\le H-h([A_j:G_j])+O(1).
\end{equation}
Divide each pair of sections by its common divisor. The resulting
ratio height is at most the height of the residual line bundle
plus $O(1)$ off the base locus. For instance, tensor the pair by
a basis of a very ample bundle $T$ with the residual bundle tensored
by $T$ very ample, bound by the height from a complete basis, then
subtract $h_T$ by the Segre height formula. The pairs are defined
on all of $U$ because $s_j$ is nonzero there. The effective difference
in \eqref{div} has a height bounded below on $U$.

\section{Excluding large prime squares}
Call a point regular if $|F(y)|\ge e^L B^{-\delta}$ and
$\gcd(F(y),G(y))\le B^\delta$, discarding also zeros of $G$.
By \eqref{small} and Lemma~\ref{gcd}, the discarded fraction
is $O(B^{-c})$. Let $\kappa,\delta,\epsilon>0$ be small constants.
Suppose a tuple of regular points has $\|a_j\|_\infty\le X^\kappa$
and $p_j^2\mid A_j$ for chosen primes $p_j>X^\eta$, not necessarily
distinct. All monomial coordinates are integral and include $1$.
The $x$-part of each monomial divides an original monomial and the
$a$-part has degree at most $d$. Hence
\[
 L-\delta\log X-O(1)\le H\le L+d\kappa\log X+O(1),
 \qquad \log X\le L\le d\log X.
\]
The lower bound uses $A_1$; the lower bound on $L$ uses that every
remaining variable occurs. The projective heights in \eqref{pair}
are at least $\log|A_j|$ and
$\log|A_j|-\log\gcd(A_j,G_j)$, respectively. The divisor heights thus
cost at most $(d\kappa+2\delta)\log X+O(1)$ each. The polar heights
sum to at most $(m+m(t-1)\kappa)\log X+O(1)$ by evaluating the
coordinate maps to $\PP^1$.

Choose a fixed set of bad primes by spreading out the open immersion
and the affine presentation of $U$. Outside that set an integral
tuple with no $A_j$ divisible by $p$ reduces into $U$ and contributes
nothing. Therefore
\[
 N^{(1)}_S(D,u)\le \log\rad|\prod_j A_j|
 \le \sum_j(\log|A_j|-\log p_j)\le tL-t\eta\log X+O(1).
\]
The radical of a product is bounded by the product of the radicals,
so repetition of the $p_j$ causes no problem. On the other hand,
\eqref{div}, \eqref{pair} and Hypothesis~\ref{hyp} give off a proper
closed set
\[
 N^{(1)}_S(D,u)\ge
 tL-\bigl(m+O_{F,t}(\kappa+\delta+\epsilon)\bigr)\log X-O(1).
\]
Choose the three small parameters so that the coefficient in
parentheses is less than $m+1$. The inequalities are incompatible for
large $X$. The tuples in question consequently lie in the exceptional
set, whose restriction to $U$ is contained in the zero locus of a
fixed nonzero polynomial in the $y_j$.

Partition each side of the box into balanced intervals of length
comparable to $\min(X_i,\lfloor X^\kappa\rfloor)$ and no longer than
$\lfloor X^\kappa\rfloor$. If the regular bad fraction in a cell is
$\beta$, the $t$-fold product of its regular bad set occupies a
fraction $\beta^t$ of the $t$-fold cell and lies entirely in the
exceptional zero set. The shortest side of this product grid is
$\gg B^\kappa$. The grid zero estimate gives
$\beta^t\ll B^{-\kappa}$, even allowing repeated points. Summing the
cell counts and restoring the nonregular points gives the second
assertion of Theorem~\ref{main}.

\section{The sieve in unequal boxes}
Put $R=B^{1/4}$. Ignore fixed constant factors for primes $p>R$ as
$B$ grows. Lemma~\ref{common} handles $p>R$ dividing two distinct
irreducible factors of $F$ at cost $O(R^{-1}+B^{-1})$ in proportion.
For one factor $f$, let $T$ be its longest relevant side. The
large-prime estimate handles $p>T^{1/4}$. For $R<p\le T^{1/4}$ the
partial derivative in the longest coordinate is coprime to $f$;
Lemma~\ref{common} removes primes dividing both. The remaining
roots on each fiber are simple modulo $p$ and lift uniquely to
modulo $p^2$. Their total proportion is bounded by
\[
 \ll_f\sum_{R<p\le T^{1/4}}(p^{-2}+T^{-1})\ll_f R^{-1}.
\]
Thus squares with prime above $R$ have a power-saving total cost
uniformly in the ratios of the sides.

For all primes $\rho_F(p^2)\ll_F p^{2m-2}$. For good primes smooth
zeros modulo $p$ give $O(p^{m-1})$ choices with $p^{m-1}$ lifts
each; singular ones are among the $O(p^{m-2})$ common zeros of
$F,G$ (none for large $p$ in one variable) and have at most $p^m$
lifts. Finitely many other primes are absorbed by the constant.

For completeness, set $b_p=\mathbf1_{p^2\mid F(x)}$. Expand
$\prod_{p\le R}(1-b_p)$ recursively using the telescoping identity
$1-\prod_p(1-b_p)=\sum_p b_p\prod_{q>p}(1-b_q)$ on each remaining
ordered list. Stop each branch when the selected prime product
exceeds $R$. Completed terms are the M\"obius terms with index
$e\le R$, while stopped branches have distinct squarefree indices
$R<e\le R^2$ and modulus at most $\mathbf1_{e^2\mid F(x)}$.
Each index has only one increasing sequence of selected primes.
For these indices $e^2\le B$, so residue counting gives
\[
 \Pr(e^2\mid F(x))
 =\frac{\rho_F(e^2)}{e^{2m}}\bigl(1+O_m(e^2/B)\bigr),
 \qquad \frac{\rho_F(e^2)}{e^{2m}}\ll_{F,\xi}e^{-2+\xi}
\]
for any fixed $\xi>0$ by multiplicativity and the prime bound.
The total stopped-branch contribution and the omitted Euler-product
tail are $O_{F,\xi}(R^{-1+\xi})$ for $0<\xi<1$, and the completed
residue-counting error is $O_{F,\xi}(R^{1+\xi}/B)$.
Together with the bound for $p>R$ this proves Theorem~\ref{main}.
A vanishing local factor precludes squarefree values; otherwise the
convergent product is positive. For $R\ge2$ the finite-prime
conditions already exclude zero values.

\section*{Scope and provenance}
The theorem concerns input density in boxes anchored at $1$, not
arbitrary translated boxes or counts of distinct square classes.
It is extracted from the squarefree-value part of the author's
research note \emph{Squarefree Values and Elliptic Progressions};
the elliptic progression results are not needed here.
AI assisted with drafting and checks. The height hypothesis is
not proved here, and the deductions have not been peer reviewed
or formally verified. No priority claim is made.


\begin{thebibliography}{9}
\bibitem{poonen} B. Poonen, \emph{Squarefree values of multivariable
polynomials}, Duke Math. J. \textbf{118} (2003), 353--373.
\href{https://arxiv.org/abs/math/0203292}{arXiv:math/0203292}.
\bibitem{bernert} C. Bernert, \emph{Do polynomial values rarely have
large multiple prime factors?}, MathOverflow (2022).
\href{https://mathoverflow.net/questions/423504}{Question 423504}.
\bibitem{vojta} OpenAI, \emph{Vojta's conjecture and strong Bombieri--Lang},
preprint, 11 December 2026.
\href{https://github.com/openai/math/tree/main/preprints/Vojtas-conjecture-and-strong-Bombieri-Lang-December-11-2026}{Manuscript and verification notes}.
\end{thebibliography}
\end{document}